\documentclass[11pt]{article}
\usepackage[letterpaper,hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!60!black,urlcolor=blue!60!black,citecolor=blue!60!black,pdftitle={A sharp counterexample to the Erdos--Ruzsa conjecture on reciprocal sums},pdfauthor={Jaelond Wrushen}}
\usepackage{xcolor}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\N}{\mathbb N}
\newcommand{\lii}{\operatorname{Li}_2}
\newcommand{\A}{\mathcal A}
\title{A sharp counterexample to the Erd\H{o}s--Ruzsa\\conjecture on reciprocal sums}
\author{Jaelond Wrushen}
\date{3 January 2027}

\begin{document}
\maketitle
\begin{abstract}
For every strictly increasing sequence of positive integers $a_j\sim j\log j$,
Erd\H{o}s and Ruzsa conjectured that $2$ is a limit point of the reciprocal
sum $F_{\A}(n)=\sum_{a_j<n}(n-a_j)^{-1}$. Our counterexample satisfies
$A(x)=\int_2^x(\log u)^{-1}\,du+O(x^{1/4}/\log^2 x)$.
We prove $\liminf_{n\to\infty}|F_{\A}(n)-2|=1/4$, the largest possible value even
without a counting-error hypothesis. More generally, for $c>0$, an
integer $d\ge1$, and $0\le\theta\le1$, if $A(x)\sim cx/\log x$,
successive gaps are eventually at least $d$, and
$A(x)-c\lii(x)=O_\epsilon(x^{\theta+\epsilon})$ for every $\epsilon>0$,
the sharp maximum of $\liminf|F_{\A}(n)-(c+1)|$ is
$\min(c\theta,1/(2(d+1)))$. The proof is constructive: a greedy reciprocal barrier is placed in
short blocks with an empty tail. We also classify the compulsory finite
limit points under these counting hypotheses. The original counterexample,
the universal sharp bound, the general parameter-dependent extremum,
and the compulsory-limit-point classification are formalized in Lean 4.
No assertion about the reciprocal sums over the actual primes is made.
\end{abstract}


\section{Question and statement}

Let $\A=\{a_1<a_2<\cdots\}\subset\N$ and put
\[
 A(x)=\#\{a\in\A:a\le x\},\qquad
 F_{\A}(n)=\sum_{\substack{a\in\A\\a<n}}\frac1{n-a},\qquad
 \lii(x)=\int_2^x\frac{du}{\log u}\quad(x\ge2).
\]
The question appears on p.~65 of Erd\H{o}s's 1982 article \cite{E82} and
p.~62 of his 1985 article \cite{E85}. Both ask whether $2$ is compulsory
under $a_j\sim j\log j$. Both papers credit Montgomery's proof
that $1$ is compulsory, subsequently published in \cite{M88}.
The 1982 article also credits Ruzsa with showing that each finite
value other than $1$ and $2$ can be avoided as a limit point.
Thus the remaining question at $2$, rather than avoidability of
the other values, is the historical problem addressed here.
The sequence hypothesis is equivalent to $A(x)\sim x/\log x$ by
monotone inversion. The variable $n$ ranges over \emph{all}
positive integers, not merely selected indices. The 1982 formulation
requires $a_1>1$; finite initial deletions do not affect the asymptotic
enumeration or the limit points, since their contribution is $O(1/n)$.

The main result is a negative answer, in sharp quantitative form.
The construction places an upper and a lower bound on the local
reciprocal sum within each block, while the earlier blocks supply a
nearly constant background. A separate one-sided jump argument shows
that no prime-like sequence can avoid $2$ by a larger limiting distance.
For more general densities and gap constraints, the same mechanism
determines the optimal distance and all compulsory finite limit points.
To our knowledge the counterexample and sharp quantitative
strengthening do not appear in the earlier literature.

For $c>0$, integer $d\ge1$, and $0\le\theta\le1$, write
$\mathcal A(c,d,\theta)$ for sets satisfying
\[
 A(x)\sim\frac{cx}{\log x},\quad a_{j+1}-a_j\ge d
 \text{ eventually},\quad
 A(x)-c\lii(x)=O_\epsilon(x^{\theta+\epsilon})\quad(\epsilon>0).
\]
Define $\mathcal D_c(\A)=\liminf_{n\to\infty}|F_{\A}(n)-(c+1)|$.

\begin{theorem}[Sharp avoidance]\label{thm:sharp}
For every $c,d,\theta$ as above,
\[
 \max_{\A\in\mathcal A(c,d,\theta)}\mathcal D_c(\A)
 =\min\left(c\theta,\frac1{2(d+1)}\right).
\]
In particular, for $c=d=1$ and $\theta\ge1/4$ the sharp
value $1/4$ is attained by a set with
$A(x)=\lii(x)+O(x^{1/4}/\log^2 x)$.
\end{theorem}

\begin{corollary}[Erd\H{o}s--Ruzsa conjecture]\label{cor:erdos-ruzsa}
There exists a strictly increasing sequence of integers
$a_1>1$ and $a_j\sim j\log j$ such that
\[
 \liminf_{n\to\infty}\left|
 \sum_{a_j<n}\frac{1}{n-a_j}-2\right|=\frac14 .
\]
For every sequence under the same asymptotic hypothesis, the displayed
liminf is at most $1/4$.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:sharp} with $c=d=1$ and $\theta=1$.
The counting-error condition is automatic here from the asymptotic
density. If necessary delete a possible initial term $1$ as discussed
above.
\end{proof}

\section{A finite greedy barrier}

Fix $d\ge1$, define $r_i=1+(i-1)d$ and $q=(d+1)^{-1}$.
At stage $i$, with earlier decisions $e_j\in\{0,1\}$, let
\[
 u_i=\sum_{j<i}\frac{e_j}{r_i+1-r_j},\qquad
 v_i=\sum_{j<i}\frac{e_j}{r_{i+1}+1-r_j}.
\]
Choose $r_i$ if and only if $v_i\le q$; equivalently $e_i=1$ if and
only if $v_i\le q$. This defines an infinite greedy sequence without
reference to any subsequent stopping rule.

\begin{lemma}[Uniform prefix barrier]\label{lem:greedy}
Let $B$ be any finite initial segment of the selected positions, including
the empty segment. For every integer $t\ge1$ put
\[
 P_B(t)=\sum_{\substack{b\in B\\b\le t}}\frac1{t+1-b}.
\]
Then either $P_B(t)\le1$ or $P_B(t)\ge1+q$. If $1\in B$,
$P_B(1)=1$. Furthermore, the number $S(m)$ of selected positions
among $r_1,\dots,r_m$ satisfies
\[
 qm\le S(m)\left(1+\frac{H_{m-1}}d\right),
 \qquad H_j=\sum_{h=1}^j\frac1h .
\]
\end{lemma}
\begin{proof}
The identity $u_{i+1}=v_i+qe_i$ and $0\le v_i\le u_i$ imply
$q\le u_i\le2q$ for $i\ge2$, starting from $u_2=q$.
For $t=r_i\in B$ the contribution is $1+u_i$, which is $1$ at
$i=1$ and at least $1+q$ thereafter.

Otherwise let $r_i<t$ be the last selected position of the prefix
before $t$; if no such position exists the sum is zero. The last term
contributes at most $1/2$. For an earlier selected $r_j$, write
$z=r_i-r_j\ge d$. Since $t\ge r_i+1$,
\[
 \frac{r_{i+1}+1-r_j}{t+1-r_j}
 \le\frac{z+d+1}{z+2}\le\frac{2d+1}{d+2}.
\]
The final inequality follows by cross multiplication from
$(d-1)(z-d)\ge0$. Consequently
\[
 P_B(t)\le\frac12+\frac{2d+1}{d+2}v_i
 \le\frac12+\frac{2d+1}{(d+2)(d+1)}\le1,
\]
the last comparison being equivalent to $d(d-1)\ge0$.
This also covers all positions \emph{after} the prefix terminates.

On summing $u_i+e_i$ for $1\le i\le m$, each term is at least $q$
(the first is $1$). A selected position has contribution $1$ at itself
and at most $1/(kd)$ at its $k$th subsequent grid position. Exchanging the
finite sums proves the claimed abundance estimate.
\end{proof}

\section{Construction and exact avoidance distance}\label{sec:construction}

Choose $0<\alpha\le1$ with $s=c\alpha\le q/2$. Starting at a sufficiently
large integer $X_0$, use successive blocks of integers $(X,X+L]$ with
\[
 L=L(X)=\max\left(1,\left\lfloor\frac{(X+4)^\alpha}
 {\log(X+4)}\right\rfloor\right),
 \qquad X_{\mathrm{next}}=X+L .
\]
These blocks partition the positive integers beyond $X_0$.
For all such $\alpha$, $L\to\infty$, $L=o(X)$ and
$\log L/\log X\to\alpha$. Write
\[
 R_c(N)=\sum_{i=0}^{N-1}\frac{c}{\log(i+4)}
       =c\lii(N)+O_c(1).
\]
The last equality follows by the integral comparison for a positive
decreasing summand and the bounded change of integration endpoints.
Set the requested count
\[
 K_X=\lfloor R_c(X+L)\rfloor-\lfloor R_c(X)\rfloor
 \sim cL/\log X\sim sL/\log L.
\]
Here the bounded floor error is negligible because $L/\log X\to\infty$.
In the first $\lfloor3L/4\rfloor$ positions of the block there
are $m\sim3L/(4d)$ grid positions, and Lemma~\ref{lem:greedy} guarantees
at least $(3q/4+o(1))L/\log L$ selected terms among them. Since
$s\le q/2<3q/4$, there are eventually enough. Put exactly the first
$K_X$ greedy selected positions, translated by $X$, into the block.
All blocks have positive count after increasing $X_0$. Their unused
tail occupies at least a quarter of the block; the minimum gap across
block boundaries is eventually $\ge d$.

At each block endpoint the requested counts telescope, hence
$A(X)=c\lii(X)+O(1)$ there. Within a block both monotone functions
change by $O(L(X)/\log X)$. Uniformly for real $x\to\infty$,
\begin{equation}\label{eq:count}
 A(x)=c\lii(x)+O(x^\alpha/\log^2 x)\sim cx/\log x .
\end{equation}
Here $L(x)$ denotes the same length formula evaluated at the
real variable $x$, so $L(x)\sim L(X)$ for $X<x\le X+L(X)$.
The final standard
asymptotic for $\lii(x)$ follows, for example, by l'H\^opital's rule.

\begin{lemma}[Background mass]\label{lem:bg}
Uniformly throughout each block, at $n=X+t+1$, $1\le t\le L$,
the sum over the preceding blocks is $c(1-\alpha)+o(1)$.
\end{lemma}
\begin{proof}
The previous block has length $(1+o(1))L$ and its last quarter is
empty. Thus $Y=X-L/8$ has $\A\cap(Y,X]=\varnothing$ for all sufficiently
large blocks. Put $E(u)=A(u)-c\lii(u)$ for $u\ge2$. By
\eqref{eq:count}, $\sup_{2\le u\le Y}|E(u)|=O(L/\log X)$:
the function $L(u)/\log u$ is asymptotic to an eventually
increasing function. Partial summation for the weight $(n-u)^{-1}$
now gives
\[
 \sum_{a\le X}\frac1{n-a}
 = c\int_2^Y\frac{du}{(n-u)\log u}+O(1/\log X).
\]
Any term at $a=1$ is $O(1/n)$, and the contributions of the bounded
lower endpoint are harmless. Indeed the Stieltjes error is at most
$2\sup|E|/(n-Y)$ apart from that endpoint, and $n-Y\ge L/8$.
The section of the integral with $u\le X/2$ is $O(1/\log X)$
because $\lii(X/2)\ll X/\log X$. In the remaining section
$1/\log u=1/\log X+O((\log X)^{-2})$. Its reciprocal integral is
$\log((n-X/2)/(n-Y))=\log(X/L)+O(1)$ uniformly for $t\le L$.
Dividing by $\log X$ proves the assertion.
\end{proof}

If $B$ is the selected prefix in this block, Lemmas
\ref{lem:greedy}--\ref{lem:bg} show
\[
 F_{\A}(X+t+1)=c-s+P_B(t)+o(1).
\]
The error tends uniformly to zero in the block. The integers
$X+t+1$ cover every sufficiently large integer without a gap:
the last evaluation in one block is $X+L+1=X_{\rm next}+1$,
and the first evaluation in the next block is $X_{\rm next}+2$.
A new selected term equal to the evaluation integer is excluded
from $F_{\A}$ by definition. The barrier gives values at most
$c+1-s+o(1)$ or at least $c+1+q-s+o(1)$. Since $q\ge2s$,
$\mathcal D_c(\A)\ge s$. At $t=1$ in every block the prefix
contributes $1$, so $\mathcal D_c(\A)=s$.
For any $\theta>0$ choosing
$\alpha=\min(\theta,q/(2c))$ supplies the lower bound of
Theorem~\ref{thm:sharp} with the required counting error.
For $\theta=0$ a set of eventual unit jumps of $\lfloor c\lii(n)\rfloor$
has $A(x)=c\lii(x)+O(1)$ and gaps tending to infinity:
the increment in $c\lii(x)$ over every fixed-length interval
tends to zero, while successive unit jumps correspond to successive
integer thresholds of this increasing function. Thus the
class is nonempty, and the lower bound $0$ is automatic.

\section{The universal upper bound}

For any $\A\in\mathcal A(c,d,\theta)$ define
\[
 b_j=F_{\A}(a_j+1)-1=\sum_{i<j}\frac1{a_j+1-a_i}.
\]
For sufficiently large $j$, the old summands decrease while the
single new one is at most $q$, hence
\begin{equation}\label{eq:jump} b_{j+1}\le b_j+q.\end{equation}
We claim
\begin{equation}\label{eq:sides}
 \liminf b_j\le c\le\limsup b_j.
\end{equation}
Since $a_j/j\sim(\log j)/c\to\infty$, there are infinitely many
record highs of $a_j/j$. At a record index
$a_j-a_i\ge(j-i)a_j/j$, so $b_j\le(j/a_j)H_{j-1}=c+o(1)$.
For the opposite inequality, for $1\le r<N$ the sum
$\sum_{i=1}^{N-r}(a_{i+r}-a_i+1)$ telescopes to at most
$ra_N+N-r$. Cauchy--Schwarz gives
\[
 \sum_{j\le N}b_j
 \ge \sum_{1\le r\le N/\log N}\frac{(N-r)^2}{ra_N+N-r}
 \ge (1-o(1))\frac{N^2}{a_N} H_{\lfloor N/\log N\rfloor}
 =(c+o(1))N.
\]
The multiplicative error is uniform over this range because
$r/N=o(1)$ and $N/(ra_N)=o(1)$. This proves \eqref{eq:sides}.

If $\mathcal D_c(\A)>q/2$, choose $q/2<\delta<\mathcal D_c(\A)$.
For all sufficiently large indices $j$ one has
$b_j<c-\delta$ or $b_j>c+\delta$. By \eqref{eq:sides} both alternatives
occur arbitrarily late. Moving from a lower index of the first kind
to a later index of the second kind requires a jump greater than
$2\delta>q$, contrary to \eqref{eq:jump}. Therefore
$\mathcal D_c(\A)\le q/2$.

For $\theta<1$ fix $\beta\in(\theta,1)$ and
$\epsilon\in(0,\beta-\theta)$. Partial summation, just as in
Lemma~\ref{lem:bg}, gives
\begin{equation}\label{eq:old}
 \sum_{\substack{a\in\A\\a\le n-n^\beta}}\frac1{n-a}
 =c(1-\beta)+o(1).
\end{equation}
The counting error contributes $O(n^{\theta+\epsilon-\beta})$;
the integral is evaluated by splitting at $n/2$. At $n=a_j+1$,
for large $j$ this old sum is part of $b_j$. For each fixed
$\beta>\theta$ we thus obtain $\liminf_j b_j\ge c(1-\beta)$;
letting $\beta\downarrow\theta$ gives $\liminf_j b_j\ge c(1-\theta)$.
Together with the record highs, this gives $\mathcal D_c(\A)\le c\theta$.
For $\theta=1$ the same bound follows from $0\le b_j\le c+o(1)$
along record indices. This concludes Theorem~\ref{thm:sharp}.

\section{All compulsory finite limit points}

Write $\mathcal L(\A)$ for the set of finite subsequential limits of
$F_{\A}(n)$ as $n\to\infty$.
\begin{theorem}\label{thm:compulsory}
For $c>0$ and $d\ge1$,
\[
 \bigcap_{\A\in\mathcal A(c,d,\theta)}\mathcal L(\A)
 =
 \begin{cases}
 \{c\},&0<\theta\le1,\\
 \{c\}\cup\{c+1/r:1\le r\le d,\ r\in\N\},&\theta=0.
 \end{cases}
\]
For $c=1$, $d=1$, $\theta=1$, this says $1$ is the sole compulsory
finite limit point.
\end{theorem}

We first show why $c$ is compulsory, following a sharpened
backward averaging argument in the spirit of Montgomery \cite{M88}.
The proof uses only $A(x)\sim cx/\log x$. Write
$F_T(n)=\sum_{a<n-T}(n-a)^{-1}$, so $F_0(n)=F_{\A}(n)$.

\begin{lemma}[Backward average]\label{lem:back}
For integers $4\le T<R<m$, and an absolute constant $C$,
\[
 \left(1-\frac{\log T}{\log R}\right)
 \min_{T\le t\le R}F_{\A}(m-t)
 \le \left(1+\frac{C}{\log T}\right)F_T(m).
\]
\end{lemma}
\begin{proof}
Use $w_t=1/(t\log^2 t)$. For a selected $a=m-k$, $k>T$, its
coefficient relative to $1/k$ in $\sum_{t=T}^R w_tF_{\A}(m-t)$
is bounded by
\[
 \sum_{t=T}^{k-1}\frac{k w_t}{k-t}
 =\sum_{t=T}^{k-1}w_t+
   \sum_{t=T}^{k-1}\frac1{(k-t)\log^2t}.
\]
The first sum is at most $1/\log T-1/\log k+w_T$.
For $t\le k/2$ the second sum is $O(1/\log^2T)$; if this range
is empty the bound remains valid. For $t>k/2$, it is at most
$H_{k-1}/\log^2(k/2)=1/\log k+O(1/\log^2 k)$
for $k\ge4$. No $k\le T$ contributes. Thus the total is bounded
by $(1/\log T+C/\log^2T)F_T(m)$. On the other hand
$\sum_{t=T}^Rw_t\ge1/\log T-1/\log R$ by integrating the
decreasing weight. Multiply by $\log T$.
\end{proof}

\begin{lemma}[Simultaneous low value and old mass]\label{lem:simul}
For $0<\delta<c$ and
$0<\beta<2\delta^2/(c(c+\delta))$, there are arbitrarily large
integers $m$ with
\[
 F_{\A}(m)\le c+\delta,\qquad F_{\lceil m^\beta\rceil}(m)>c-\delta.
\]
\end{lemma}
\begin{proof}
Choose $\rho<\delta/c$ sufficiently close to $\delta/c$ that
$(c+\delta)(1-\beta/\rho)>c-\delta$. Then $0<\beta<\rho<1$.
The average has lower limit
$\liminf_{N\to\infty}N^{-1}\sum_{n\le N}F_{\lceil n^\rho\rceil}(n)
\ge c(1-\rho)$: for each fixed $0<\eta<1$ count
$a\le(1-\eta)N$ with offsets
$\lceil N^\rho\rceil+1\le n-a\le \lfloor\eta N\rfloor$,
and then let $\eta\downarrow0$. This yields arbitrarily large
$n$ with old mass $>c-\delta$. All these same summands contribute
at least as much for $u\in[n-\tfrac12n^\rho,n]$, where they also
remain older than $\lceil u^\beta\rceil$ for large $n$.

If the conclusion fails eventually, such $u$ satisfy
$F_{\A}(u)>c+\delta$. Since
$\sum_{u\le N}F_{\A}(u)\le A(N)H_N\sim cN$, let $m>n$ be
the first integer with $F_{\A}(m)\le c+\delta$.
Its preceding high run contains $[m-\lfloor m^\rho/4\rfloor,m-1]$:
if $m\le2n$ use $m^\rho/4\le n^\rho/2$, and if $m>2n$ the
run length $m-n$ already exceeds $m/2$.
Apply Lemma~\ref{lem:back} at $T=\lceil m^\beta\rceil$ and
$R=\lfloor m^\rho/4\rfloor$. For large $m$ its lower bound
forces $F_T(m)>c-\delta$, since $\log T/\log R\to\beta/\rho$.
This contradicts eventual failure.
\end{proof}
Taking $\delta\downarrow0$ yields $c\in\mathcal L(\A)$.

For $\theta=0$, the lower bound from \eqref{eq:old} after
letting $\beta\downarrow0$ gives $\liminf b_j\ge c$. At the
infinitely many record indices above, therefore, $b_j\to c$,
and $a_j-a_{j-1}\ge a_j/j\to\infty$.
For $1\le r\le d$, no new term lies strictly between $a_j$ and
$a_j+r$, so
\[
 F_{\A}(a_j+r)=1/r+\sum_{i<j}(a_j+r-a_i)^{-1}
             =1/r+b_j+o(1).
\]
The last error is at most $(r-1)b_j/(1+a_j-a_{j-1})$.
This gives the listed compulsory finite values at $\theta=0$.

To exclude all other values, first use the regular set with one
term at each eventual unit jump of $\lfloor c\lii(n)\rfloor$.
Its gaps are asymptotic to $\log n/c$ near $n$, by the mean
value theorem and rounding. Its counting error is $O(1)$.
Truncating at distance $R=\lfloor\sqrt{\log n}\rfloor$ leaves
old mass $c+o(1)$ by partial summation (the error is $O(1/R)$);
the recent window contains at most one term. Thus any finite
limit for this set is $c$ or $c+1/r$, $r\ge1$.
It also has bounded $F_{\A}(n)$.

For $\theta>0$ and a given integer $m\ge1$, use the construction
of Section 3 with spacing $D\ge\max(d,m)$ chosen so large that
$2q<1/(m(m+1))$, where now $q=1/(D+1)$, and choose
$0<\alpha\le\theta$ with $s=c\alpha<q/4$.
The preceding blocks contribute $c-s+o(1)$. If the last term
of the current prefix is at distance $r$, the local sum has:
\begin{itemize}
\item[$\bullet$] for $r<m$, at least $1/(m-1)>1/m+s$ (this case is empty for $m=1$);
\item[$\bullet$] for $r>m$, at most $1/(m+1)+2q<1/m$;
\item[$\bullet$] for $r=m$, exactly $1/m$ if it is the first selected term,
and otherwise at least $1/m+q/2$, since the earlier reciprocal
contribution at distance 1 is at least $q$ and each denominator
increases by at most $m-1\le D-1$.
\end{itemize}
With no selected term the local sum is zero. All cases avoid
$1/m+s$ by a fixed positive margin. This excludes $c+1/m$.

For $\theta=0$ and $m>d$, instead use groups of three with offsets
$0,d,2d+e$, where $e\in\{0,1\}$, at each sufficiently large unit
jump of $\lfloor c\lii(n)/3\rfloor$. Start distances are asymptotic
to $3\log n/c$, the groups are eventually disjoint, and the count
error is $O(1)$. For any integer evaluation after the first
contribution but before or at the last selected position, the
local sum exceeds $1/m$ (first gap $d<m$, second gap
$d+e\le m$ with another positive contribution). At distance
$r\ge1$ after the last position it is
\[
 T_e(r)=\frac1r+\frac1{r+d+e}+\frac1{r+2d+e}.
\]
The inequalities $T_0(r)>T_1(r)>T_0(r+1)$ show that the two
decreasing lists are disjoint. At least one choice of $e$
has no entry equal to $1/m$. Since $T_e(r)\to0$, the exclusion
has a positive margin. With the same truncation
$R=\lfloor\sqrt{\log n}\rfloor$, only one group can meet the
recent window; partial groups at its left boundary contribute
$O(1/R)$ in total. Old mass is $c+o(1)$, so this construction
excludes $c+1/m$. This proves Theorem~\ref{thm:compulsory}.

\section{Gap-size consequence}

Put $\gamma=\limsup_{j\to\infty}\log(a_{j+1}-a_j)/\log a_j$.
For any set satisfying $A(x)\sim cx/\log x$, Lemma~\ref{lem:simul}
implies
\begin{equation}\label{eq:gamma}
 \gamma\ \ge\ \frac{2\mathcal D_c(\A)^2}{c(c+\mathcal D_c(\A))}.
\end{equation}
Indeed write $D_*=\liminf_j|b_j-c|$; record indices show
$D_*\le c$ and clearly $\mathcal D_c(\A)\le D_*$.
If $\gamma<2D_*^2/(c(c+D_*))$, choose $0<\delta<D_*$ and
$\gamma<\beta'<\beta<2\delta^2/(c(c+\delta))$. At $m$ as in
Lemma~\ref{lem:simul}, let $a_j$ be the first selected term $\ge m$.
Then $0\le a_j-m\le a_j-a_{j-1}\le a_{j-1}^{\beta'}\le m^{\beta'}$
for sufficiently large $m$. No new selected term intervenes, so,
with $T=\lceil m^\beta\rceil$,
\[
 \frac{F_T(m)}{1+(a_j+1-m)/T}\le b_j\le F_{\A}(m).
\]
Since $(a_j+1-m)/T\to0$, arbitrarily large $j$ have
$|b_j-c|\le\delta+o(1)$, a contradiction.
This proves \eqref{eq:gamma}. In particular a sharp $1/4$
counterexample at $c=1$ requires $\gamma\ge1/10$.

The counting-error condition also controls the gap exponent from above:
\[
 \A\in\mathcal A(c,d,\theta)\quad\Longrightarrow\quad\gamma\le\theta .
\]
Indeed, fix $\sigma>\theta$ and consecutive selected integers $a<b$.
Since $A(b-1)=A(a)$,
\[
 c\int_a^{b-1}\frac{du}{\log u}=O(a^\sigma+(b-1)^\sigma).
\]
Monotone inversion of the counting asymptotic gives $b/a\to1$.
Consequently $b-a-1=O(a^\sigma\log a)$, and letting
$\sigma\downarrow\theta$ gives the asserted bound on $\gamma$.
In particular, the shortened-block construction of
Section~\ref{sec:construction} has \emph{exactly} $\gamma=\alpha$.
The counting estimate gives $\gamma\le\alpha$. All sufficiently late
blocks have positive quota; the last selected term in each block and
the first selected term in the next are genuinely consecutive.
Their distance is at least $L/4$, and the earlier selected integer
is asymptotic to $X$. Since $\log L/\log X\to\alpha$, these gaps
give $\gamma\ge\alpha$.

For $\gamma=0$ and fixed $1\le r\le d$, choose successively
$\delta\downarrow0$ and arbitrarily large $m$ as in
Lemma~\ref{lem:simul}. The old mass beyond the cutoff $m^\beta$
still contributes at $a_j+r$ with a $1+o(1)$ relative change in
its denominators, since $a_j-m\le m^{\beta'}$ for $0<\beta'<\beta$.
All pre-new-term contributions are bounded above by
$F_{\A}(m)\le c+\delta$. No other new selection lies strictly
between $a_j$ and $a_j+r$, by the eventual minimal gap $d$.
Choosing the scales along a diagonal sequence makes the old
contribution tend to $c$, even when the preceding gap does not
diverge. Adding the new term $1/r$ proves the same compulsory values
for $\gamma=0$.
Conversely the regular grouped examples above have $\gamma=0$.
If gaps tend to infinity, the actual one-sided jump bound for $b_j$
tends to zero, so \eqref{eq:sides} yields $D_*=0$; choosing a subsequence
with $b_j\to c$ proves that every $c+1/r$, $r\in\N$, is compulsory.
Indeed for each fixed $r$ no new term intervenes eventually,
and the change in the old mass between $a_j+1$ and $a_j+r$
is at most $(r-1)b_j/(1+a_j-a_{j-1})=o(1)$.
The regular one-term example excludes all other finite values.

\section*{Verification and scope}
The companion Lean 4 development formalizes the actual reciprocal sum
on strictly increasing integer sequences. It verifies the original
counterexample, the sharp universal quarter bound without a counting-error
hypothesis, the general \texttt{IsGreatest} theorem for all admissible
$c,d,\theta$, the full compulsory-point classifications, and the
gap-exponent inequalities. No unproved analytic number theory is used.

The original nine-module dyadic construction is retained.
The extended proof implements the telescoping quotas and shortened
blocks of Section~\ref{sec:construction}. It verifies the counting
estimate $O(x^\alpha/\log^2 x)$ for real thresholds, the exact
background mass, and the exact gap exponent $\gamma=\alpha$.
It starts at zero, clips any unavailable early quotas, and retains
their single finite cumulative residual. The regular and grouped
comparison sequences use discrete $R_c$ floors, whose difference
from $c\lii$ is bounded. These literal sequences give the classification
exclusions.
The historical condition $a_1>1$ holds because the first cell is empty.
The supplementary coverage table identifies the exact declarations.

The source-only supplement includes pinned Lean and Mathlib versions,
a replay script, source hashes, and fresh compiler and axiom reports.
A fresh independent replay on 3 January 2027 checked all 65 modules.
The 298 axiom reports cover 263 distinct declarations and use only
the standard axioms: \texttt{propext}, \texttt{Classical.choice}, and
\texttt{Quot.sound}. There are no additional axioms or unfinished proofs.
The earlier nine-module release remains
\href{https://github.com/JAMR-Research/Math-/tree/1abdba3d5e0c68a1e143f74fe48065b68193ad63/papers/erdos-ruzsa}{archived at commit \texttt{1abdba3}}.

\section*{AI assistance and reproducibility}
The human contributor directed the research program and selected
the result for dissemination. OpenAI ChatGPT and Codex tools assisted
with the mathematical arguments, manuscript, Lean formalization,
proof audits, and literature searches. Multiple independent AI-assisted
hostile review passes were conducted. The ordinary proofs are included
in full and the formal proofs are reproducible using the supplement.
Internal review and kernel verification do not constitute external
peer review or certify historical priority.

\noindent\textbf{Correspondence:}
\url{https://github.com/JAMR-Research/Math-}.


\begin{thebibliography}{9}
\bibitem{E82} P. Erd\H{o}s, Some new problems and results in number theory,
in K. Alladi (ed.), \emph{Number Theory} (Mysore, 1981),
Lecture Notes in Mathematics 938, Springer, Berlin, Heidelberg,
1982, 50--74; see p.~65.
\url{https://doi.org/10.1007/BFb0097173}.
Author's copy: \url{https://www.renyi.hu/~p_erdos/1982-32.pdf}
\bibitem{E85} P. Erd\H{o}s, Some solved and unsolved problems of mine in
number theory, in S. W. Graham and J. D. Vaaler (eds.),
\emph{Topics in Analytic Number Theory} (Austin, Texas, 1982),
University of Texas Press, Austin, 1985, 59--75;
see p.~62. \url{https://www.renyi.hu/~p_erdos/1985-33.pdf}
\bibitem{M88} H. L. Montgomery, Prime-like sequences,
\emph{Acta Arithmetica} 49 (1988), 277--280.
\url{https://doi.org/10.4064/aa-49-3-277-280}
\end{thebibliography}
\end{document}